\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,longtable,array,calc,graphicx}
\usepackage[margin=25mm]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{xurl}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}

\begin{document}
\begin{center}\Large\bfseries A nine-state counterexample to the finite-type question for birecurrent sets\par\medskip\large\normalfont Siyuan Li\end{center}
Dolce, Perrin, Restivo, Reutenauer and Rindone ask the following question at the \href{https://reutenauer.math.uqam.ca/wp-content/uploads/2024/05/Birecurrent.pdf\#page=21}{end of §3.7 of \emph{Birecurrent sets}, p. 633}. If a finite maximal prefix code is indecomposable and is not synchronized, must it be the left root of some dense birecurrent set of finite type?

\textbf{The answer is no.} We construct a code \(X\) of 133 words over three letters. It is finite, maximal, indecomposable and not synchronized. Every dense birecurrent set with left root \(X\) has an infinite right root.

\href{https://reutenauer.math.uqam.ca/wp-content/uploads/2024/05/Birecurrent.pdf\#page=19}{Theorem 3.7.1, p. 631} guarantees a dense birecurrent set with that left root. The question concerns the additional requirement of finite type. It is distinct from both the earlier synchronized-or-bifix conjecture discussed in §3.7 and Schützenberger\textquotesingle s factorization conjecture for finite maximal codes.

\section{1. Conventions}\label{conventions}

Let \(A\) be a finite alphabet and \(A^\ast\) its free monoid, with empty word \(\varepsilon\). A prefix code is a set of nonempty words in which no word is a proper prefix of another. It is maximal if it admits no proper extension as a prefix code over \(A\). Write \(X^\ast\) for all finite concatenations of words in \(X\), including \(\varepsilon\).

\begin{itemize}
\tightlist
\item
  A prefix code \(X\) is \textbf{indecomposable} if every prefix code \(Z\) over \(A\) with \(X\subseteq Z^\ast\) satisfies \(Z=A\) or \(Z=X\).
\item
  A prefix code is \textbf{synchronized} if some word has rank one in the minimal deterministic automaton for \(X^\ast\). The rank of a word is the number of distinct images of states on which it is defined. For a complete automaton, rank one means that the word sends all states to a single state.
\end{itemize}

We follow \href{https://reutenauer.math.uqam.ca/wp-content/uploads/2024/05/Birecurrent.pdf\#page=3}{§§2--3 of the paper}. Minimal deterministic automata use nonempty left quotients, so transitions may be partial. A complete automaton has a transition at every state for every letter. A language \(S\) is \textbf{dense} if every word occurs as a contiguous factor of a word of \(S\). Write \(w^R\) for the reversal of a word and \(S^R\) for the set of reversals of the words in \(S\). A \textbf{birecurrent} language is recognizable, and the minimal deterministic automata for \(S\) and \(S^R\) are both strongly connected. In particular both automata are finite.

A \textbf{first-return word} takes the initial state back to itself after a positive number of steps, with no earlier positive return. In the minimal automaton of \(S\) these words form the \textbf{left root} of \(S\). Indeed, cutting a loop at its successive visits to the initial state gives its unique factorization into first returns. The \textbf{right root} consists of the reversals of the first-return words in the minimal automaton of \(S^R\). The language is \textbf{of finite type} if both roots are finite. See \href{https://reutenauer.math.uqam.ca/wp-content/uploads/2024/05/Birecurrent.pdf\#page=9}{§3.3, pp. 621--622}.

\section{2. The code}\label{the-code}

Take \(A=\{a,b,c\}\) and \(Q=\{0,\ldots,8\}\). Start at state 0 and read words from left to right. The entry in row \(d\) and column \(q\) is the state \(q\cdot d\).

\begin{longtable}[]{@{}llllllllll@{}}
\toprule\noalign{}
State & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
a & 1 & 2 & 0 & 0 & 2 & 7 & 8 & 2 & 0 \\
b & 3 & 5 & 6 & 4 & 0 & 3 & 0 & 4 & 0 \\
c & 7 & 0 & 8 & 0 & 8 & 7 & 8 & 8 & 0 \\
\end{longtable}

The two rows for \(a,b\) come from \href{https://reutenauer.math.uqam.ca/wp-content/uploads/2024/05/Birecurrent.pdf\#page=11}{Example 7, Table 1, p. 623} of Dolce et al. (\href{https://arxiv.org/pdf/1703.10081v3\#page=11}{Table 3.1 in the preprint}), with all state numbers decreased by one. A backtracking search supplied the third row. It preserves the four triples used below and keeps the graph acyclic after deletion of state 0, while allowing a cycle away from the initial subset in the reverse construction. The proof uses only the displayed transitions.

Let \(X\) be the set of first-return words at 0 in this automaton. After deletion of 0 a topological order is

\[
1,\ 5,\ 3,\ 7,\ 4,\ 2,\ 6,\ 8.
\]

Consequently every infinite input from 0 has a first return within nine steps. Thus \(X\) is finite. The first-return condition makes it a prefix code. Extending any finite word to an infinite input shows that it is prefix-comparable with some member of \(X\), proving maximality.

For the exact count, start with weight 1 at 0. At each step propagate the current weights once along each of the three letters, record the weight arriving at 0 and discard that weight before continuing. The counts at lengths 1 through 9 are \(0,3,7,18,31,32,24,18,0\). Thus \(|X|=133\) and the maximum length is 8.

In increasing order of state number, reaching words are

\[
\varepsilon,\ a,\ aa,\ b,\ bb,\ ab,\ aab,\ c,\ cc.
\]

Every state can reach 0 by acyclicity off 0 and completeness. With 0 as its sole final state the automaton recognizes \(X^\ast\), by cutting at returns to 0.

\section{3. No reset word}\label{no-reset-word}

In order, let \(B_1,B_2,B_3,B_4\) be the sets

\[
\{0,1,2\},\quad \{3,5,6\},\quad \{0,3,4\},\quad \{0,7,8\}.
\]

For each letter the following entries give the indices of the image sets \(B_i\cdot d\).

\begin{longtable}[]{@{}lllll@{}}
\toprule\noalign{}
Letter & 1 & 2 & 3 & 4 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
a & 1 & 4 & 1 & 1 \\
b & 2 & 3 & 3 & 3 \\
c & 4 & 4 & 4 & 4 \\
\end{longtable}

Every word therefore maps \(B_1\) onto a three-element set. Suppose the minimal automaton of \(X^\ast\) had a reset word. Append a word taking the resulting state to a final state. Such a continuation exists because all original states can reach 0. All nine states are reachable, so each has a corresponding state in the minimal automaton with the same accepted continuations. The extended word would therefore be accepted from every original state, sending all nine to the sole final state 0. This contradicts the triple calculation.

\section{4. Indecomposability}\label{indecomposability}

Suppose \(X\subseteq Z^\ast\) for an arbitrary prefix code \(Z\). By maximality of \(X\), every \(z\in Z\) is prefix-comparable with some \(x\in X\). If \(x\) were a proper prefix of \(z\), the first factor of its \(Z\)-factorization would be a proper prefix of \(z\) in \(Z\). Hence every \(z\) is a prefix of a word of \(X\).

For each \(d\in A\) we have \(d^3\in X\). Its factorization over \(Z\) uses powers of \(d\), and a prefix code contains at most one positive power of \(d\). Thus the unique such power in \(Z\) has length \(\ell_d\in\{1,3\}\).

Let \(r_d(q)\) be the least positive number of repetitions of \(d\) needed to reach 0 from \(q\). The transition table gives

\begin{longtable}[]{@{}llllllllll@{}}
\toprule\noalign{}
State & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7 & 8 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(r_a\) & 3 & 2 & 1 & 1 & 2 & 3 & 2 & 2 & 1 \\
\(r_b\) & 3 & 4 & 2 & 2 & 1 & 3 & 1 & 2 & 1 \\
\(r_c\) & 3 & 1 & 2 & 1 & 2 & 3 & 2 & 2 & 1 \\
\end{longtable}

If \(z\in Z\) is a proper prefix of a word of \(X\), put \(q=0\cdot z\). No positive return has occurred, so \(q\ne 0\). For every \(d\) the word \(zd^{r_d(q)}\) belongs to \(X\). Its factorization over \(Z\) must start with \(z\) by the prefix property. The remaining power of \(d\) gives \(\ell_d\mid r_d(q)\).

If \(Z\) contains a letter, take it as \(z\). The corresponding state is 1, 3 or 7. None of the entries in these three columns is divisible by 3, so every \(\ell_d\) equals 1 and \(Z=A\).

Otherwise all three lengths equal 3. The only nonzero column with all entries divisible by 3 is column 5. The only edge into 5 is from 1 on \(b\), and the only edge into 1 is from 0 on \(a\). Thus \(ab\) is the only possible proper prefix of a word of \(X\) that could belong to \(Z\). But \(ababaa\in X\), so if \(ab\in Z\), its factorization would start with two copies of \(ab\), leaving \(aa\in Z^\ast\). This contradicts \(\ell_a=3\). Hence \(Z\subseteq X\), and \(X\subseteq Z^\ast\) forces \(Z=X\) by the prefix property of \(X\).

\section{5. Why every possible witness reduces to a final set on the nine states}\label{why-every-possible-witness-reduces-to-a-final-set-on-the-nine-states}

Suppose a dense birecurrent language \(S\) has left root \(X\) and finite right root. We begin with an arbitrary such language. Since each \(x\in X^\ast\) labels a loop at the initial state of the minimal automaton for \(S\), we have

\[
xv\in S\iff v\in S
\qquad (x\in X^\ast,\ v\in A^\ast).
\]

The minimal automaton of \(S^R\) is finite and strongly connected by birecurrence. It is also complete. Indeed, \(S^R\) is dense. If a transition were missing, start with the whole state set and choose a state in the current nonempty image. Take it to the source of the missing transition by strong connectivity, then read the missing letter. This strictly reduces the size of the image, since a partial deterministic map cannot increase its size and the chosen state has no image under this word. Iteration gives a word readable from no state, contradicting density.

Every infinite path from the initial state of this reverse-language automaton must return to that state. Otherwise each arbitrarily long prefix avoiding a return could be followed by a shortest path back to the initial state. This would yield first-return words of unbounded length, contradicting finiteness of the right root. Applying this to the input consisting solely of \(d\) gives a loop \(d^{k_d}\) with \(k_d>0\) for each letter \(d\). Reading this loop before \(u^R\) and reversing gives

\[
u\in S\iff ud^{k_d}\in S
\qquad (u\in A^\ast).
\]

Now suppose \(0\cdot u=0\cdot v=q\) in the nine-state automaton. Set \(r=r_a(q)\) and choose a multiple \(m\) of \(k_a\) with \(m\ge r\). Both \(ua^r\) and \(va^r\) belong to \(X^\ast\) because they lead to 0. The two equivalences above give

\[
u\in S\iff ua^m\in S\iff a^{m-r}\in S
\iff va^m\in S\iff v\in S.
\]

Thus membership depends only on the state reached. There exists \(T\subseteq Q\) with

\[
S=\{u\in A^\ast:0\cdot u\in T\}.
\]

This conclusion required no assumption that the displayed automaton was minimal for \(S\) or for \(X^\ast\).

\section{6. Two complementary possibilities}\label{two-complementary-possibilities}

Reachability and three applications of the suffix equivalence give \(q\in T\iff q\cdot d^{3k_d}\in T\). In state order, the transformations induced by \(a^3\) and \(b^3\) have respective image lists

\[
(0,1,2,2,1,0,1,1,2),\qquad (0,4,3,3,4,0,4,3,4).
\]

Each fixes every point of its image, so each is idempotent. Hence for \(d=a,b\) we have \(q\in T\iff q\cdot d^3\in T\). In particular membership is constant on the fibers of each map. Put \(D=\{0,5\}\). The two partitions into fibers are

\[
\begin{aligned}
a^3 &: \quad D,\ \{1,4,6,7\},\ \{2,3,8\},\\
b^3 &: \quad D,\ \{1,4,6,8\},\ \{2,3,7\}.
\end{aligned}
\]

The second partition links the two blocks outside \(D\) in the first. Thus \(T\) is a union of classes of the partition into \(D\) and its complement. The empty language is not dense, and \(A^\ast\) has left root \(A\ne X\). Only \(D\) and \(Q\setminus D\) remain.

\section{7. Unbounded first returns in the reverse language}\label{unbounded-first-returns-in-the-reverse-language}

Start the reverse subset automaton at \(T\). From a subset \(U\) the transition on \(d\) leads to \(\{q\in Q:q\cdot d\in U\}\). A subset is final precisely when it contains 0. Reading \(w\) from \(U\) gives the inverse image of \(U\) under \(w^R\), by induction on length. Thus the automaton recognizes \(S^R\).

Every reachable nonempty subset survives in the minimal automaton of \(S^R\). Indeed, for \(q\in U\) choose \(v\) with \(0\cdot v=q\). Reading \(v^R\) from \(U\) leads to a final subset, so its quotient is nonempty. For two distinct subsets choose \(q\) in their symmetric difference. The same word \(v^R\) distinguishes them.

For \(T=D\) the transitions give

\[
D\xrightarrow{b}\{1,4,6,8\}\xrightarrow{a}\{0,6\}
\xrightarrow{c}\{1,3,8\}\xrightarrow{a}\{0,6\},
\qquad
\{1,3,8\}\xrightarrow{b}D.
\]

The four subsets are nonempty, proper and pairwise distinct. Inverse images commute with complementation in \(Q\), so the same paths with all subsets complemented apply when \(T=Q\setminus D\). In both cases the words

\[
ba(ca)^ncb,\qquad n\ge 0,
\]

return to the initial state for the first time at their last letter. These paths persist in the minimal automaton by distinguishability. Their lengths \(4+2n\) are unbounded, contradicting finiteness of the right root. This proves the claim.

\section{Reference}\label{reference}

Francesco Dolce, Dominique Perrin, Antonio Restivo, Christophe Reutenauer and Giuseppina Rindone. \href{https://doi.org/10.1142/S0218196718500285}{Birecurrent sets}. \emph{International Journal of Algebra and Computation} \textbf{28} (4), 613--652 (2018). \href{https://reutenauer.math.uqam.ca/wp-content/uploads/2024/05/Birecurrent.pdf}{Journal text} · \href{https://arxiv.org/pdf/1703.10081v3\#page=22}{Preprint, §3.7, p. 22}.

\par\medskip\begingroup\small\noindent\textbf{Contribution and verification.} Siyuan Li organized the project and maintains its public materials. Codex agents searched for the transition row, drafted and checked the proof and produced the Lean formalization. AI also assisted with preparation of this edition. Review to date was internal. No priority claim is made.\par\noindent\href{https://github.com/SatoriYoukai/birecurrent-counterexample/tree/b7a82f34a0a7cf43829c9443bc2d6117db6b3611}{Public project materials, revision \texttt{b7a82f34a0}.}\par\endgroup
\end{document}